\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[british]{babel}
\usepackage[left=26mm,right=26mm,top=22mm,bottom=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Automorphisms of the Lazebnik--Ustimenko graphs},
 pdfauthor={Bernardo Quintero},
 pdfsubject={Incidence graphs, semisymmetry and automorphism groups},
 pdfkeywords={Lazebnik--Ustimenko graphs, semisymmetry, vertex transitivity, automorphism groups, finite fields}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\SL}{\mathrm{SL}_2}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Cg}{\mathrm{GL}_e(2)}
\newcommand{\G}{\Gamma}
\newcommand{\id}{\mathrm{id}}
\newcommand{\slie}{\mathfrak{sl}_2}
\newcommand{\FF}{\mathbb F}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\printdoi}[1]{\href{https://doi.org/#1}{doi:\,\nolinkurl{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\title{\bfseries Automorphisms of the\\Lazebnik--Ustimenko graphs}
\author{Bernardo Quintero\\[-1pt]\small\href{https://orcid.org/0009-0001-4667-150X}{ORCID 0009-0001-4667-150X}}
\date{22 December 2026}

\begin{document}
\maketitle
\begin{abstract}
Can one tell a point from a line in a Lazebnik--Ustimenko graph
without seeing the coordinates? Over a field of even order greater
than two, the answer is yes precisely when $k\equiv3\pmod4$ and $k\ge7$.
We give an elementary proof using families of walks with common
endpoints, without the classification of finite simple groups.
This proof is formalized in Lean. We also determine the full automorphism groups of the
connected components in characteristic two and over the field of
three elements. Together with the known low dimensions and
Graham's theorem for $k\ge4$ and odd fields of order greater
than three, this answers a question of Lazebnik and Wang.
The even-field criterion corrects a previously stated transitivity
assertion. Extra automorphisms occur at five parameter pairs. The proof
identifies their source in the commutators of two groups of
elementary matrices.
\end{abstract}

\section{Introduction}

Start at a vertex in a regular bipartite graph. Suppose every
edge looks the same. Can the graph still tell you on which side
you started?

The graphs $D(k,q)$ of Lazebnik and Ustimenko~\cite{LU,LUW} give
both answers, even with the field fixed. Their points and lines
are two copies of $F^k$, where $F=\FF_q$, $q=p^e$ is a prime
power and $k\ge2$. The incidence equations determine a neighbour
uniquely once its first coordinate is given. Every vertex has exactly $q$ neighbours.
The graph is edge-transitive. We write $CD(k,q)$ for any one
of its isomorphic components. A regular edge-transitive graph
that is not vertex-transitive is called \emph{semisymmetric}.

\begin{theorem}\label{thm:which}
A component $CD(k,q)$ is vertex-transitive precisely when
\[
       q=2 \qquad\text{or}\qquad k\not\equiv3\pmod4
       \qquad\text{or}\qquad k=3\ \text{and $q$ is even}.
\]
The same criterion holds for $D(k,q)$.
In every other case $D(k,q)$ is semisymmetric.
Its components are semisymmetric as well.
\end{theorem}

In particular $D(7,4)$ is semisymmetric. This corrects the
even-field assertion in~\cite[Proposition~41 and Theorem~42,
p.~40]{LW}. There, evenness of either $k$ or $q$ is asserted to
suffice for the displayed interchange and for vertex transitivity.
The original theorem of Lazebnik and Ustimenko~\cite[Theorem~3.2]{LU} assumes that \emph{both} are even.
The issue goes beyond the formula for one map. In the dimensions
$4r-5$ with $r\ge3$, no automorphism can carry a point to a
line over any field with more than two elements.

We give two routes to the even-field assertion. A reader interested
only in transitivity can go from the matrix model in
Section~\ref{sec:edges} to Appendix~\ref{sec:fans}. The proof there
is elementary. It uses a family of walks that leave a vertex in
all possible directions and meet again at another vertex. In half
the dimensions in question just the existence of such a family
distinguishes the sides. In the other half the second steps of the
walks recover enough of the coordinates to distinguish them.
The even-field criterion, including the passage from the graph
to every component, is formalized in Lean; its precise scope
and the finite checks are described in Appendix~\ref{sec:scope}.

\subsection{The group}

Lazebnik and Wang~\cite[Problem~44, p.~41]{LW} ask for the
automorphism group of $CD(k,q)$. Fix one component and write
$\G$ for the subgroup preserving its two parts. Put
\[
 m=k-\left\lfloor\frac{k-2}{4}\right\rfloor,\qquad
 \delta=\begin{cases}1 & q=4,\ k\ge4,\\ 0 &\text{otherwise}.\end{cases}
\]
For $q>2$ the component has $q^{m-\delta}$ vertices on each
side. In Section~\ref{sec:edges} we realize its edges as the
elements of a \mbox{$p$-group} $G$ of order $q^{m+1-\delta}$ generated
by two copies $U(a),V(b)$ of the additive group of $F$.
Left multiplication by $G$ acts regularly on edges.

\begin{theorem}\label{thm:group}
Let $q=p^e>2$. Except in the five cases below,
\[
     \G=G\rtimes\big((F^\times\times F^\times)\rtimes
                  \Gal(F/\FF_p)\big).
\]
The stabilizer of the identity edge in $\G$ acts on the parameters $a,b$
by independent scalings and one common field automorphism.
In particular $|\G|=e(q-1)^2q^{m+1-\delta}$.
\begin{itemize}
\item For $(k,q)=(3,4),(4,4),(4,8)$,
$\G=G\rtimes(\Cg\times\Cg)$. The two parameters admit
independent invertible $\FF_2$-linear maps.
\item For $(k,q)=(3,3),(7,3)$ put $r=(k+5)/4$ and let
\[
 H=\ker\big(\SL(\FF_3[t]/(t^r))\longrightarrow\SL(\FF_3)\big).
\]
Then $\G=H\rtimes(C_2^3\rtimes S_3)$ in its action on lines.
The three signs and the permutation act on three specified
cyclic subgroups of $H$ as in Section~\ref{sec:three}.
The orders are $1\,296$ and $34\,992$, respectively.
\end{itemize}
\end{theorem}

The corresponding full automorphism orders appear in Erskine's
computations~\cite[Table~7.1, p.~105]{E}. The theorem identifies the groups
and proves that these are all the exceptions.

Here and below a description by generators includes their action
on the graph. To obtain $\Aut CD(k,q)$, retain $\G$ in the
semisymmetric cases. In the other cases adjoin the following
interchange of the two parts, doubling the order.
\begin{itemize}
\item If $k\not\equiv3\pmod4$, exchange $U(a)$ and $V(a)$ for
each $a$.
\item If $k=3$ and $q$ is even, send $U(a)$ to $V(a)$ and
$V(b)$ to $U(b^2)$. The square of this interchange is the field
automorphism $x\mapsto x^2$. When $q=4$ one may also exchange
the two parameters without squaring.
\end{itemize}
For $q=2$, let $P_2$ be the least power of two at least
$\lceil k/2\rceil+2$. Each component is a cycle of length $2P_2$,
with dihedral group of order $4P_2$. Finally the full group of
$D(k,q)$ is the wreath product of the component group with the
symmetric group on the components.

\subsection{Earlier work and proof strategy}

The cases $k=2,3$ are the Wenger graphs $W_1(q),W_2(q)$.
Lazebnik and Viglione~\cite[Theorem~1]{LV} proved the
vertex-transitivity criterion for them. The survey~\cite[Section~4.4.2]{LW} credits the full groups in these
dimensions to Viglione's thesis~\cite{V}. See also Cara, Rottey
and Van de Voorde~\cite[Theorem~3.10 and Corollary~5.2]{CRV} for a geometric treatment that
includes $W_2(q)$ for odd $q\ge5$. We include the small
dimensions to exhibit the exceptional actions and the change
at dimension seven.

Erskine~\cite[Theorem~7.4]{E} proved vertex transitivity for
$k\not\equiv3\pmod4$. His Table~7.1 contains small group orders,
and his Conjecture~7.10 predicts the general order for odd $q>3$.
The printed conjecture puts the congruence on $q$.
Graham~\cite[Theorem~1 and Remark~2]{G} proved the order formula
with the intended congruence on $k$ and determined the groups
for $k\ge4$ and odd $q>3$. The conjecture's separate assertion
about regularity on $3$-arcs fails over extension fields, as
Graham also shows. In that range
Theorems~\ref{thm:which} and~\ref{thm:group} are his results.
We treat all fields together to show why the argument changes
at $q=3$ and in characteristic two.

Here is the main difficulty. Nothing in the abstract graph
labels a vertex with its first coordinate. Following Graham's
use of blocks and normal quotients, we first recover the partition
by this coordinate on \emph{at least one} side. For this we use the common normal quotient
of Giudici, Li and Praeger~\cite[Theorem~1.1]{GLP}, together
with the restriction on subgroups of prime-power index in
Guralnick's theorem~\cite{Gu}. If both partitions are known, four
successive changes of coordinate encode products in the field.
If only one is known, the other side carries a regular group.
Commutators in this group recover a low-degree curve and hence
the missing restrictions on the labels.

Section~\ref{sec:edges} constructs the edge group and
Section~\ref{sec:labels} recovers a partition. In
Section~\ref{sec:two} we handle two known partitions and rule
out all remaining interchanges. Section~\ref{sec:one} identifies
the regular group needed when only one partition is known.
Sections~\ref{sec:odd} and~\ref{sec:even} determine its
automorphisms in odd and even characteristic, respectively.
Appendix~\ref{sec:fans} gives the independent proof by walks,
and Appendix~\ref{sec:scope} records the scope of the formal
proof and the finite computations.
\section{Two operations on an edge}\label{sec:edges}

\subsection{How much of a matrix specifies an edge?}

We use the positive presentation of $D(k,q)$ in~\cite[Proposition~38 and the equations following it]{LW}.
Write a point as $u$, a line as $l$, and put $x=u_1$, $y=l_1$.
The incidence equations are
\begin{equation}\label{eq:inc}
 u_2+l_2=xy,\qquad u_3+l_3=xl_2,\qquad
 u_i+l_i=\begin{cases}
   y u_{i-2} & i\equiv0,1\pmod4,\\
   x l_{i-2} & i\equiv2,3\pmod4
 \end{cases}\quad(i\ge4).
\end{equation}
We stop at index $k$, so for $k=2$ only the first equation is used.
We call $x$ and $y$ the \emph{labels} of the two vertices. An edge
can be changed by adding $a$ to $y$ at fixed $u$, or by adding $b$
to $x$ at fixed $l$. In each case~\eqref{eq:inc} determines all
coordinates of the new edge.

These operations have a useful polynomial description. See Hughes~\cite[Section~3.2]{H} for the walk matrix starting at the zero
edge. For the regular edge action and coset description see
Ustimenko~\cite{U}, in particular the results on pp.~224 and
227 of the original edition discussed in~\cite[Section~1.2]{G}. We need the precision at an arbitrary starting edge.
Extend the two coordinate lists indefinitely, subject to~\eqref{eq:inc}, and form
\begin{equation}\label{eq:matrix}
 M=\begin{pmatrix}
 1+u_2X^2+\sum_{j\ge0}u_{4j+6}X^{2j+4} &
 yX+\sum_{j\ge0}l_{4j+4}X^{2j+3} \\
 xX+\sum_{j\ge0}u_{4j+3}X^{2j+3} &
 1+l_2X^2+\sum_{j\ge0}l_{4j+5}X^{2j+4}
 \end{pmatrix}.
\end{equation}
The extension always exists since we may choose further point
coordinates and solve for the line. If $M=(P\ Q)$ in columns,
$Q-yXP$ depends only on $u$ and $P-xXQ$ only on $l$. For example
$[X^3](Q-yXP)_1=l_4-yu_2=-u_4$. All the other coefficients
follow from the two branches of~\eqref{eq:inc}.
Thus the changes described above act on the right by the shears
\[
       U(a)=I+aXE_{12},\qquad V(b)=I+bXE_{21}.
\]
In particular, moving to another edge at a vertex costs just one
matrix multiplication.

Put $N=\lceil k/2\rceil+2$. Work over $F[X]/(X^N)$, in the
group $\mathcal J_N$ of determinant-one matrices congruent to $I$
modulo $X$ with diagonal entries even in powers of $X$ and
off-diagonal entries odd in powers of $X$. If $k\equiv3\pmod4$,
factor out the central subgroup
\begin{equation}\label{eq:blind}
              \{I+cX^{N-1}E_{12}:c\in F\}.
\end{equation}
In all cases $G$ denotes the subgroup generated by $U(a),V(b)$
in the resulting group. We retain the notation for their images.

\begin{lemma}\label{lem:edges}
Starting at any fixed edge, two words in the changes give the same
edge if and only if they represent the same element of $G$.
Points and lines of its component correspond to the sets $gU$ and
$gV$, respectively, where $U=\{U(a):a\in F\}$ and similarly for
$V$. Incidence is nonempty intersection.
\end{lemma}
\begin{proof}
After the labels and $u_2,l_2$, the coordinates of indices
$2i-1,2i$ contribute one entry each to the bottom and top rows of
degree $i+1$, for $i\ge2$. The other coordinate of each index
is recovered by incidence. Thus a return to the same edge requires
$MW=M$ modulo $X^N$, except possibly for the top-row entry of degree
$N-1$ when $k$ is odd. Here $W$ is the product of the changes.
Since $M(0)=I$, multiplication by $M^{-1}$ leaves a discrepancy
in this last position unchanged. For $k\equiv1\pmod4$ it is
diagonal, so $\det W=1$ rules it out. For $k\equiv3\pmod4$
it is exactly~\eqref{eq:blind}. Conversely that coefficient
affects no coordinate of the given edge. This proves the return
test, which applied to one word followed by the inverse of the
other gives the first assertion. The second follows by varying
the opposite endpoint.
\end{proof}

All components therefore have the same description. Isomorphisms
between components preserve the two vertex types and extend to
automorphisms of the whole graph by exchanging those components.
Thus an automorphism carries the zero point and zero line to
the respective endpoints of any prescribed edge. We take that
zero edge as identity and work in its component.
A zero-edge flip exchanges the two endpoints of this edge.
Vertex transitivity of $D(k,q)$ is equivalent to a zero-edge flip.
Vertex transitivity of any component is likewise equivalent
to a zero-edge flip of the whole graph. An isomorphism with the
zero component transports an interchange, an automorphism of
that component extends by the identity elsewhere, and a global
zero-edge flip restricts to that component.
The coefficients of $X$ in positions $12,21$ are the labels $y,x$,
respectively. Left multiplication by $G$ preserves incidence.
So do independent scalings of the two parameters and a common field
automorphism. Indeed a coefficient of a word in a fixed position
and degree is a sum of alternating monomials with fixed numbers
of $U$ and $V$ parameters. This observation works also when the
product of the two scale factors is a nonsquare. If~\eqref{eq:blind} is absent, conjugation by the permutation matrix
interchanging the two axes exchanges $U$ and $V$ and hence
interchanges the parts.

For $q=2$ the component is a cycle. To find its length let
$W=U(1)V(1)$. The first term of $W-I$ is $X$ times the
permutation matrix just used. In characteristic two
$W^{2^i}-I=(W-I)^{2^i}$, whose first term is visible whenever
$2^i<N$. In fact a missing position can occur only in odd degree
at least three. Thus $W$ has order $P_2$, the least power of two
at least $N$. The alternating walk around the cycle returns to
its starting edge after $2P_2$ changes. This recovers the binary
girth law of Cheng, Chen and Tang~\cite{CCT}, also proved by
Hughes~\cite[Proposition~19]{H}.

\subsection{Counting the edges}\label{sec:count}

From this point through Section~\ref{sec:even}, assume $q>2$. We give the count because the generators
used to prove it will also detect the extra symmetries. For known
component counts see~\cite{LUWC,LVC}. We use
$[g,h]=ghg^{-1}h^{-1}$ and say that a matrix \emph{starts in
degree $j$} when the first nonzero term after $I$ has degree $j$.

\begin{lemma}\label{lem:jets}
Before quotienting by~\eqref{eq:blind}, the shears $U(a),V(b)$ generate $\mathcal J_N$
unless $q=4$ and $N\ge4$. In that case they generate a subgroup
of index four, containing all matrices congruent to $I$ modulo
$X^4$. In every case $|G|=q^{m+1-\delta}$.
\end{lemma}
\begin{proof}
At each odd degree there are two free off-diagonal entries.
At each positive even degree there is one free diagonal entry
since the determinant determines the other. For matrices starting
in an even degree the leading coefficient has trace zero. It is
enough to generate each possible leading term, cancel it, and
continue to the next degree.

In odd characteristic the first term of the commutator of two
matrices starting in degrees $i,j$ is their matrix bracket in
degree $i+j$, provided it is nonzero. The bracket of $E_{12}$
and $E_{21}$ gives $\diag(1,-1)$. Bracketing this with either
unit gives that unit times $2$ or $-2$. Induction now generates
every required coefficient.

Suppose the characteristic is two. Here $\diag(1,-1)=I$ and
the preceding induction stops. We keep an even degree and the
following odd degree together. Through degrees two and three,
after removing degree one, the commutator $[U(a),V(b)]$ gives
\begin{equation}\label{eq:low}
                       (ab,a^2b,ab^2)
\end{equation}
in positions $11,12,21$ of the corresponding degrees. These
triples add under multiplication. Their span over $\FF_2$ is
all that is possible at these degrees, since the subgroup
killing the labels is generated by rectangular commutators.
Indeed their subgroup is normalized by $U$ and $V$ by the
identities for $[uu',v]$ and $[u,vv']$, and the quotient has
just the two additive label groups.

For $q\ge8$ the triples span $F^3$. A trace functional with
coefficients $\alpha,\beta,\gamma$ vanishing on them gives,
on varying $b$,
\[
       \alpha a+\beta a^2+(\gamma a)^{q/2}=0
                 \quad(a\in F).
\]
The exponents are distinct and less than $q$. For $q=4$ the
last entry of~\eqref{eq:low} is the square of the second and
the first two span $F^2$ by the same trace argument. If degree
three is omitted one retains just $ab$. If only its upper slot
is lost, $(ab,ab^2)$ spans $F^2$, also for $q=4$.

For the higher degrees we record a formula for later use.
Write $g=\left(\begin{smallmatrix}A&B\\C&D\end{smallmatrix}\right)$
before truncation. Direct multiplication gives
\begin{equation}\label{eq:bracket}
 [g,U(x)]-I=
 \begin{pmatrix}
 xXAC&xX(1+A^2)+x^2X^2AC\\
 xXC^2&xXAC+x^2X^2C^2
 \end{pmatrix}.
\end{equation}
Interchanging the axes gives the corresponding formula for $V$.
Put $g_3=[V(b),U(a)]$ and $g_5=[g_3,V(c)]$. Since the entries
$B,C,D$ of $g_3$ are $a^2bX^3,ab^2X^3,1+abX^2+a^2b^2X^4$,
\begin{equation}\label{eq:g5}
 g_5=I+a^2bcX^4I+a^2bc(b+c)X^5 E_{21}\pmod {X^6}.
\end{equation}
Taking $b=c$ supplies every scalar in degree four. Distinct
nonzero $b,c$ give every lower coefficient in degree five as
$a$ varies. Interchanging the axes gives the upper ones.

Suppose now that $j\ge5$ is odd and we have obtained a word
$g_j$ with diagonals $1$ modulo $X^{j-1}$, lower entry
$dX^j$ modulo $X^{j+2}$ and upper entry zero modulo $X^{j+2}$.
Then~\eqref{eq:bracket} gives
\begin{equation}\label{eq:pair}
  [g_j,U(x)]=I+xdX^{j+1}I+x^2dX^{j+2}E_{12}
                            \pmod {X^{j+3}}.
\end{equation}
The terms involving $1+A^2$ start no earlier than $2j-1>j+2$.
Use the other direction at the next step. For fixed $xd\ne0$,
two distinct choices of $x$ cancel the scalar and yield a pure
off-diagonal term. All its nonzero values arise this way, since
every nonzero element of $F$ is a sum of two distinct nonzero
elements. Thus every pair of degrees is generated. At the last
degree we simply retain the available entries.

Before quotienting, the number of free field entries is
$2\lfloor N/2\rfloor+\lfloor(N-1)/2\rfloor$, with the one
loss at $q=4$ just described. Factoring out~\eqref{eq:blind}
removes one entry when $k\equiv3\pmod4$, except at
$(k,q)=(3,4)$. There the subgroup in~\eqref{eq:blind} meets
the generated group trivially, since a pure upper entry in
degree three would violate the square relation in~\eqref{eq:low}. Substitution gives
the stated exponent.
\end{proof}

In particular the degree-one map $G\to F^2$ is its Frattini
quotient. Indeed $G$ is a finite \mbox{$p$-group} generated by the two
elementary abelian groups $U,V$, and all $2e$ independent
generators survive in this quotient. We will use the elementary
consequence that a subgroup mapping onto both coordinates
jointly must equal $G$.
\section{Recovering a partition from the graph}\label{sec:labels}

There are two partitions into $q$ classes, one for the points
and one for the lines, given by equality of labels. We do not
assume that an automorphism respects either of them. The next
lemma is the only part of the first reduction that uses the
classification of finite simple groups.

\begin{lemma}\label{lem:simple}
Let $p$ be a prime and $S$ a finite nonabelian simple group.
Any proper subgroup
of $p$-power index is maximal, self-normalizing and has no proper
subgroup of $p$-power index. If a direct product of nonabelian
simple groups acts faithfully and transitively on a set of
$p$-power size, a stabilizer is the product of its intersections
with the factors. Each intersection is nontrivial and has the
three properties above in its factor. The stabilizer itself has
no proper subgroup of $p$-power index.
\end{lemma}
\begin{proof}
This argument shortens Graham's prime-power-index step~\cite[Proposition~10]{G} and applies to every prime.
The actions in Guralnick's Corollary~2~\cite{Gu} are primitive,
including the rank-three case. This proves maximality. A subgroup
of the indicated index is nontrivial, so simplicity gives
self-normalization. A smaller subgroup of $p$-power index in it
would contradict the same maximality assertion applied to the
smaller subgroup in $S$.

For the product let $B$ be a stabilizer. Each factor $S_i$ is
normal, so its orbits have equal size, a power of $p$. Faithfulness
makes this size greater than one. The projection of $B$ to $S_i$
normalizes $B\cap S_i$ and hence equals it. This proves the
product assertion. A subgroup of $p$-power index in $B$ meets
each direct factor of $B$ in $p$-power index, and so contains
them all.
\end{proof}

\begin{proposition}\label{prop:one}
At least one of the two label partitions is invariant under
$\G$. If the graph admits an interchange, both partitions are
invariant under $\G$ and every interchange carries each to the
other.
\end{proposition}

\begin{proof}
First, as in Graham~\cite[Lemma~5]{G}, every proper block
of $\G$ on points lies in one label class. To see this, take a block containing the identity point
$U$. The subgroup of $G$ stabilizing the block contains $U$
and is transitive on it, since $G$ is transitive on points.
The scalings fix $U$ and hence normalize this subgroup. Its
projection to the two labels contains one full axis. If it
contained an element off that axis, scaling would give the
whole of $F^2$. The Frattini argument at the end of
Section~\ref{sec:count} would make the block improper.
The assertion for lines follows in the same way.

Suppose a normal subgroup of $\G$ is transitive on points and
intransitive on lines. Every one of its line orbits then meets
the star of a fixed point. Since the $q$ neighbours have distinct
labels, there must be exactly $q$ orbits, the label classes.
The argument works in either direction. If neither partition
is invariant, every normal subgroup is therefore transitive on
both sides or intransitive on both.

We now specialize the normal-quotient argument of~\cite[Theorem~1.1 and Section~5]{GLP}. Assuming neither partition is
invariant, choose $M\lhd\G$ maximal among
the normal subgroups intransitive on both sides. Project each
vertex to its $M$-orbit and join two orbits when they contain an
incident pair. This projection is locally bijective. Indeed the
neighbours of any representative have different labels and each
adjacent orbit meets this neighbourhood. It follows also that
$M$ acts freely on vertices, since an element fixing a vertex
fixes its neighbours and then the whole component.

The quotient is connected, has valency $q$, and has a power of
$p$ vertices on each side, at least $q$. Every nonidentity normal
subgroup of $\G/M$ is transitive on both sides by maximality.
In particular $\G/M$ acts faithfully on each side. Every local
action is doubly transitive, since the original translations and
scalings still induce the affine group on the neighbours.

Take a minimal nonidentity normal subgroup $W$ of $\G/M$.
If it is abelian, it is regular on both parts. We use the
regularity obstruction of Graham~\cite[Lemma~8, Case~A1]{G}. Let $l_0$ be
incident with $u_0$ and write the neighbours of $u_0$ as
$w_i l_0$, $w_i\in W$. They include $l_0$, and the $w_i$
generate $W$ by connectedness. An element fixing $u_0$ and all
these neighbours centralizes every $w_i$ by regularity on
lines. It therefore fixes both parts pointwise. But the scaling
which multiplies point labels alone by a nonidentity scalar
fixes the zero point and all its neighbours, and still moves
point labels in the quotient. This uses $q>2$.

Otherwise $W$ is a direct product of nonabelian simple groups.
At each vertex its stabilizer is normal in the local stabilizer
in $\G/M$, so its action on neighbours is transitive or trivial
by primitivity. The first possibility gives a subgroup of index
$q$, excluded by Lemma~\ref{lem:simple}. Hence every
$W$-stabilizer fixes every neighbour. The stabilizers of two
adjacent vertices therefore contain each other. They coincide
throughout the connected quotient and faithfulness makes them
trivial, again contradicting the lemma.

This proves the first assertion. An interchange normalizes
$\G$ and takes an invariant partition into $q$ classes to such
a partition on the opposite side. By the block assertion at
the start, the latter must also be the label partition.
\end{proof}
\section{When both label partitions are known}\label{sec:two}

Assume that $\G$ preserves both partitions. This section also
applies to any proposed interchange, by Proposition~\ref{prop:one}.
Compose with a left translation to fix the identity edge. Let
$f,g$ be the resulting permutations of the line and point labels,
respectively, interpreted as labels on the opposite sides for
an interchange. They fix zero. Once we prove that they are additive,
the image of every word is known. A change by $a$ at any label
$z$ then becomes a change by $f(z+a)-f(z)=f(a)$, and similarly
for $g$.

\subsection{Rectangles in the labels}

Let $K$ be the subgroup of $G$ with both labels zero.
Its left action is precisely the kernel in $\G$ of the action
on the two label sets. Indeed $K$ is transitive on edges with
both labels zero. A label-preserving map fixing one edge fixes
its neighbours and hence the whole component. Consequently
the automorphism fixing the identity edge acts on $K$ by
conjugation, even in the interchange case. For
\[
       R(a,b)=[U(a),V(b)]
\]
this action sends $R(a,b)$ to $R(f(a),g(b))$, or to
$R(g(b),f(a))^{-1}$ in the interchange case. To see this,
follow the four changes of the labels
\[
    (0,0),\quad(a,0),\quad(a,b),\quad(0,b),\quad(0,0).
\]
The two labels return to zero, but the edge may have changed.
Comparing the resulting edges gives the claimed conjugation rule
without using additivity.

For a matrix of $K$ use subscripts for coefficients of $X$,
with $A,B,C,D$ as in~\eqref{eq:bracket}. In all formulas retain
only the positions present in $G$. This includes a last
diagonal entry recovered using the determinant. For example
at $k=5$ the identity $A_4=A_2^2-D_4$ holds on $K$. We first handle odd
characteristic, where the ordinary commutator subgroup suffices.

\begin{lemma}\label{lem:oddrect}
In the two-partition setup above, for odd $q$ the permutations
$f,g$ have the form
$f(a)=\lambda a^\theta$, $g(b)=\mu b^\theta$, for some
$\lambda,\mu\in F^\times$ and $\theta\in\Gal(F/\FF_p)$.
\end{lemma}
\begin{proof}
We refine the rectangular-commutator argument of
Graham~\cite[Lemma~4(3)]{G}.
The map with coordinates
\[
              A_2,\quad B_3,\quad C_3,\quad A_4-A_2^2/2
\]
is additive on products in $K$. The correction in the last
coordinate removes the cross term $A_2 A'_2$, where primes
refer to the second factor. Its kernel is
$[K,K]$. In fact the kernel consists of matrices trivial through
degree four. Every higher odd degree $j$ is generated by
brackets of degrees $2,j-2$, and every higher even degree by
brackets of degrees $3,j-3$, as in Lemma~\ref{lem:jets}.
On $R(a,b)$ these coordinates are
\begin{equation}\label{eq:oddrect}
                ab,\quad -a^2b,\quad ab^2,\quad a^2b^2/2.
\end{equation}

Conjugation therefore gives $\pm f(a)g(b)$ as an $\FF_p$-linear
function of the available entries of~\eqref{eq:oddrect}. Extend
this function linearly to the ambient space. An additive map
$F\to F$ is represented by a linear combination over $F$ of
$z^{p^i}$, $0\le i<e$, by independence and dimension.
It follows that the exponent pairs of $f(a)g(b)$ belong to
\[
         \bigcup_{0\le i<e}
         \{p^i,2p^i\}\times\{p^i,2p^i\}.
\]
Here we represent functions by polynomials of degree less than
$q$ in each variable. The two supports occur as a Cartesian
product, and the sets $\{p^i,2p^i\}$ are disjoint. Thus for
one common $i$ each permutation is a polynomial of degree at
most two in $z^{p^i}$. A genuine quadratic cannot permute an
odd field, by reflection in its axis. This proves the claim.
\end{proof}

\subsection{The extra coordinates in characteristic two}

Write $\Phi(K)=K^2[K,K]$ in characteristic two. The quotient
$K/\Phi(K)$ is the largest elementary abelian quotient of $K$.
The scalar in degree two that obstructed the generation argument
in Lemma~\ref{lem:jets} now leaves two further coordinates.

\begin{lemma}\label{lem:fratt}
If $q=2^e\ge8$, the following map induces an injection of
$K/\Phi(K)$ into the additive group of the displayed
coordinate space over $F$:
\[
       (A_2,B_3,C_3,B_5+A_2B_3,C_5+A_2C_3).
\]
Here an unavailable coordinate is omitted; at $k=7$ the entire
coordinate $B_5+A_2B_3$ is omitted. On $R(a,b)$ the map
has values
\begin{equation}\label{eq:five}
               (ab,a^2b,ab^2,a^3b^2,a^2b^3).
\end{equation}
\end{lemma}
\begin{proof}
Matrix multiplication and $A_2=D_2$ give additivity and the
formula. To identify the kernel, remove the scalar in degree
four by multiplying by a square $R(a,b)^2$. This square starts
with $(ab)^2X^4I$ after the identity for $ab\ne0$, and has no
term of degree five. It remains to generate all pairs of degrees
$6,7$ and higher inside $[K,K]$.

For odd $j\ge3$ and $h\in K$, direct multiplication yields
\[
 [h,I+uX^j E_{12}]
  = I+uC_3 X^{j+3}I+u A_2^2 X^{j+4}E_{12}
                                      \pmod {X^{j+5}},
\]
where the coefficients are those of $h$. This is~\eqref{eq:bracket} with $xX$ replaced by $uX^j$ and
$2j+3>j+4$. We may prescribe $C_3$ and $A_2$ freely and may
also interchange the axes in the full matrix group, by
Lemma~\ref{lem:jets}. Taking images in $G$ gives every
available coefficient, including a final unpaired scalar.
This proves the kernel assertion.
\end{proof}

\begin{lemma}\label{lem:add}
In the two-partition setup above, in characteristic two the
permutations $f,g$ are additive.
For $N\ge5$ they are independent scalings of one common field
automorphism.
\end{lemma}
\begin{proof}
For $q=4$ every permutation fixing zero is additive. Let $q\ge8$
and write $\nu_i=2^i$ with indices read modulo $e$. The first
coordinate in Lemma~\ref{lem:fratt} shows, as in
Lemma~\ref{lem:oddrect}, that the support of $f(a)g(b)$ is
contained in the pairs
\[
 (\nu_i,\nu_i),\quad(2\nu_i,\nu_i),\quad(\nu_i,2\nu_i),\quad
 (3\nu_i,2\nu_i),\quad(2\nu_i,3\nu_i),
\]
using positive residues modulo $q-1$. This list is an upper
bound, with more entries than needed at low precision. The
$3\nu_i$ are distinct and disjoint from the $\nu_i$, by cyclic
shift of their binary digits. If $3\nu_i$ occurs in $f$, then
$g$ has only exponent $2\nu_i$. But the coordinate $f(a)g(b)^2$
would have the forbidden pair $(3\nu_i,4\nu_i)$. Both degree-three
coordinates are available whenever degree five occurs, so this
argument also works for an interchange. The same reasoning
applies to $g$. Only powers of two remain, proving additivity.

Returning to all even $q\ge4$, we can now replace every
parameter in a word by its image.
If $N\ge5$, congruence modulo $X^6$, truncated to visible
entries, is preserved. For $N\le6$ this is equality in $G$.
For larger $N$ let $T$ be the normal closure of all words
$[g_5(a,b,c),U(x)]$ and the words obtained by interchanging
the two shears. Here $g_5$ is the exact nested commutator
in~\eqref{eq:g5}. Each generator, even after parameter
replacement and possible reversal of directions, is trivial
through degree five by~\eqref{eq:g5} and~\eqref{eq:pair}.
So both $T$ and its image lie in the reduction kernel.

Conversely these generators give all pairs in degrees six
and seven by the two-choice cancellation in the proof of
Lemma~\ref{lem:jets}. Commuting with further shears stays
inside $T$ by normality and supplies every subsequent pair
by~\eqref{eq:pair}. Cancelling successive terms shows that
$T$ is the entire kernel. This proves invariance.

Taking $c=b$ in~\eqref{eq:g5} gives the scalar $(ab)^2$ in
degree four and zero in degree five. Comparison of two such
words shows that $f(a)g(b)$ depends only on $ab$, since the
scalar remains visible and squaring is injective. Setting one
factor equal to $1$ in the two ways gives
\[
       \frac{f(a)}{f(1)}=\frac{g(a)}{g(1)}=\theta(a),
             \qquad \theta(ab)=\theta(a)\theta(b).
\]
Together with additivity this proves the second assertion.
\end{proof}

\subsection{Interchanges and the low dimensions}

\begin{proposition}\label{prop:noswap}
For $k\equiv3\pmod4$ and $q>2$, there is no interchange unless
$k=3$ and $q$ is even.
\end{proposition}
\begin{proof}
An interchange would put us in the two-partition case. In odd
characteristic, or if $k\ge7$, the preceding lemmas would
force the parameter replacements to be two scalings and a
common field automorphism, with the directions exchanged.
In the group \emph{before} taking~\eqref{eq:blind}, choose a
word equal to $I+X^{N-1}E_{12}$. This is possible by
Lemma~\ref{lem:jets}, including for $q=4$ and $N\ge6$.
The word fixes the initial edge. Its image has nonzero lower
entry in degree $N-1$ and is otherwise the identity to this
precision. Indeed alternating monomials in each coefficient
scale together, and the axes have been exchanged. That lower
entry is visible. This contradiction proves the assertion.
\end{proof}

It remains to identify the actions for $N\le4$ in characteristic
two. For $N=3$ the rectangle depends precisely on $ab$, giving
the field automorphism as above. For $N=4$ the group $K$ is
central, since the leading degree-two coefficient is scalar.
The commutator is the bilinear map over $\FF_2$ given by
\begin{equation}\label{eq:tensor}
    R(a,b)=(ab,a^2b,ab^2)\quad(k=4),\qquad
    R(a,b)=(ab,ab^2)\quad(k=3).
\end{equation}
Every element of $G$ has a unique expression $U(a)V(b)z$
with $z\in K$. Multiplication uses addition and just the
central commutator~\eqref{eq:tensor}. Thus additive bijections
on $U,V,K$ compatible with this map give graph automorphisms.

In particular for $k=3$ the assignments
\[
 U(a)\longmapsto V(a),\qquad V(b)\longmapsto U(b^2),\qquad
         (s,t)\longmapsto(t,s^2)\quad\text{on }K
\]
give an interchange. Its square is the common Frobenius.
By Proposition~\ref{prop:one}, both partitions are therefore
invariant in this case too. This proves
Theorem~\ref{thm:which}, in view of
Proposition~\ref{prop:noswap}, the edge model in
Section~\ref{sec:edges} and the binary calculation.

For $(k,q)=(3,4),(4,4),(4,8)$ the induced map
$F\otimes_{\FF_2} F\to K$ is an isomorphism. Indeed it is
surjective by~\eqref{eq:low}, and the dimensions agree,
$e^2=2e$ for $(3,4)$ and $(4,4)$, and $e^2=3e$ for $(4,8)$. Independent additive
bijections on the two factors are therefore possible, as is
the exchange of factors. Lemma~\ref{lem:add} proves that
there are no other part-preserving actions fixing the edge.

In the remaining cases let $i,j$ be indices of powers of two
occurring respectively in $f,g$. For $k=4$, $e\ge4$, the
three outputs in~\eqref{eq:tensor} require $j-i$ and
$j-i\pm1$ all to belong to $\{0,1,-1\}$ modulo $e$.
Thus $j=i$. For $k=3$, $e\ge3$, the two outputs require
$j-i,j-i+1\in\{0,1\}$, again giving $j=i$. The supports
each consist of a single common power. This finishes
Theorem~\ref{thm:group} whenever both partitions are invariant.
\section{When only one partition is known}\label{sec:one}

Assume now that one label partition is invariant under $\G$
and the other is not. By Proposition~\ref{prop:one} and the
interchanges already constructed, we need consider only
\[
       k=4r-5,\qquad r\ge2,\qquad N=2r,
\]
with $r\ge3$ in characteristic two. Denote the side with
invariant labels by $\mathcal A$ and the other side by
$\mathcal B$. The letters do not prescribe which side consists
of points. That distinction will matter over $\FF_3$.

\subsection{A regular action on the opposite side}

Let $H$ be the subgroup of $G$ changing the $\mathcal A$-label
by zero. Each vertex of $\mathcal B$ lies on just one edge
whose $\mathcal A$-label is zero. Thus $H$ acts regularly on
$\mathcal B$. Identify the vertices there with $H$, taking the
initial vertex to $1$. A move through an $\mathcal A$-vertex
of label $x$ which increases the $\mathcal B$-label by $a$ is
right multiplication by
\[
        T_x(a)=V(x)U(a)V(-x)
\]
if $\mathcal A$ consists of points. If $\mathcal A$ consists
of lines, first exchange the matrix axes and the names of the
two shears. The same formula then applies. Such moves generate
$H$ by connectedness. The neighbourhoods of the $\mathcal A$-vertices
are exactly the sets $hT_x(F)$.

Put $t=X^2$. Multiply the upper-right entry by $X$ and divide
the lower left by $X$. This is diagonal conjugation over Laurent
series, and all resulting entries are polynomials in $t$ for a
word in the $T_x$. We get
\begin{equation}\label{eq:slope}
       T_x(a)=I+atN_x,\qquad
       N_x=\begin{pmatrix}-x&1\\-x^2&x\end{pmatrix},
                   \qquad N_x^2=0 .
\end{equation}
Write $\widehat H$ for the group generated by~\eqref{eq:slope}
modulo $t^{r+1}$. To obtain $H$ from $\widehat H$, retain the
entries through the degrees in the following table.
\[
\begin{array}{c|ccc}
  \mathcal A&\text{diagonals}&\text{upper right}&\text{lower left}\\ \hline
  \text{points}&r-1&r-1&r-1\\
  \text{lines}&r-1&r&r-2
\end{array}
\]
Indeed~\eqref{eq:blind} removes the last upper entry before
the change of variable in the first case and the last lower
entry in the second. These projections respect multiplication.
In the second case a discarded lower coefficient can first
affect a diagonal in degree $r$ and the upper entry in degree
$r+1$, since all off-diagonal entries are multiples of $t$.

The following generation property will be used once in proving
normality. We give the proofs together with the calculations of
the abelianizations in Sections~\ref{sec:odd} and~\ref{sec:even}.
They use only the matrices~\eqref{eq:slope}, independently
of the normality proposition that follows.

\begin{lemma}\label{lem:delete}
For $q\ge5$ the subgroups $T_x(F)$ with any one $x$ omitted
generate $\widehat H$, and hence $H$. Equivalently in the
component, any two vertices of $\mathcal B$ can still be
joined after all $\mathcal A$-vertices of one label are deleted.
\end{lemma}

\subsection{Why the regular group is normal}

\begin{proposition}\label{prop:normal}
Under the one-partition assumption, $H$ is normal in $\G$.
\end{proposition}

\begin{proof}
Let $L\lhd\G$ be the kernel on the $\mathcal A$-labels, so
$H\le L$. Choose a maximal member $M$ of the family of normal
subgroups of $\G$ contained in $L$ and intransitive on
$\mathcal B$. Its orbits on each side are proper blocks, hence
contained in label classes. As in Proposition~\ref{prop:one},
$M$ is free on vertices and the projection to the orbit graph
is locally bijective.

\smallskip
\noindent\emph{The orbit graph has no four-cycle.}
We use the rectangle-lifting argument of
Graham~\cite[Lemma~6(3)]{G}.
The $\mathcal B$-orbits of $M$ are strictly smaller than
label classes. Otherwise they would give the second invariant
partition. A four-cycle would lift to a walk between two vertices
of the same $\mathcal B$-orbit. Translate the initial edge to
the identity. The labels along the lifted walk, starting on
$\mathcal B$, would be
\[
                  0,\quad0,\quad a,\quad b,\quad0
                       \qquad (a,b\ne0).
\]
When $\mathcal B$ consists of lines, the last line equals the
translate of the first by $R(a,b)$. Indeed the final $V(-b)$
in this word merely restores the point label to zero. Thus
$R(a,b)$ stabilizes the initial block. The scalings fix this
block and give all rectangles $R(a',b')$. These generate $K$,
which is transitive on the $\mathcal B$-vertices of label zero.
This contradicts the strict containment. The argument for points
exchanges the two shears.

In particular $\G/M$ acts faithfully on the $\mathcal B$-side
of the orbit graph. Fixing that side pointwise fixes each
opposite vertex, since distinct opposite vertices cannot share
two neighbours. An element fixing all orbits agrees with an
element of $M$ on one vertex and then everywhere by local
bijectivity.

\smallskip
\noindent\emph{A minimal normal subgroup is abelian.}
Choose a minimal nonidentity normal subgroup $W$ of $\G/M$
contained in $L/M$. It exists since $H$ is transitive on
$\mathcal B$. By maximality of $M$, the group $W$ is transitive
on the $\mathcal B$-side of the orbit graph. Its orbits on the
other side are precisely the $q$ label classes. Indeed every
$\mathcal B$-vertex has one neighbour of each $\mathcal A$-label,
and $W$ preserves those labels. For the same reason the
stabilizer in $W$ of any $\mathcal A$-vertex is transitive on
its neighbours.

Suppose that $W=\prod_i S_i$ is a product of nonabelian simple
groups. By Lemma~\ref{lem:simple}, the $\mathcal B$-side can be
identified with $\prod_i S_i/P_i$, where $\prod_i P_i$ fixes
the initial vertex. As in Graham~\cite[Lemma~9 and
Appendix~C.13]{G}, every overgroup of this stabilizer in $W$
is obtained by replacing some $P_i$ by $S_i$. Indeed each
projection is either $P_i$ or $S_i$ by maximality. In the latter
case the intersection with $S_i$ is normal in $S_i$ and
contains $P_i\ne1$.

For each label $x$, the initial vertex has one neighbour of
label $x$. Its stabilizer contains $\prod_i P_i$, and its
neighbourhood is therefore obtained by varying a nonempty
set $I_x$ of coordinates freely. The sets $I_x$ are pairwise
disjoint, since otherwise two such neighbourhoods would share
at least two vertices. This description holds throughout by
translation in $W$. For $q=3,4$ it is impossible already by
size, since a nonabelian simple group has no proper subgroup
of index at most four. For $q\ge5$, delete one label $x$ on
the $\mathcal A$-side. No remaining move can change a coordinate
in $I_x$, so the $\mathcal B$-side becomes disconnected. But
paths avoiding that label in the original graph project to
paths avoiding it here, contrary to Lemma~\ref{lem:delete}.
This proves the assertion.

\smallskip
\noindent\emph{The preimage of $W$ is $H$.}
The abelian group $W$ is regular on the $\mathcal B$-side.
For label $x$, all the $\mathcal A$-vertices of that label
have the same stabilizer $W_x$ in $W$, of order $q$ by local
transitivity and regularity. These subgroups generate $W$ by
connectedness. The image of $H$ normalizes every $W_x$ since
it preserves all $\mathcal A$-labels.

We use Graham's fixed-point count~\cite[Lemma~7]{G}.
Fix $x,y$. Let $T_y(F)$ act by conjugation on $W_x\setminus\{1\}$.
Scaling the $\mathcal B$-labels by $\lambda$ normalizes $W_x$
and conjugates $T_y(a)$ to $T_y(\lambda a)$. Thus each of
the $q-1$ nonzero parameters fixes the same number $f$ of
elements. Burnside counts $q-1$ fixed points for the identity parameter
and $f$ for each of the other $q-1$ parameters. The number of orbits is
\[
                     \frac{(q-1)(1+f)}q.
\]
Its integrality forces $f=q-1$. Thus the image of $H$ centralizes
$W$. The centralizer of a regular abelian permutation group is
the group itself, as is seen by prescribing the image of $1$.
By faithfulness the image of $H$ lies in $W$. The preimage of
$W$ has order $|M||W|=|\mathcal B|=|H|$ since $M$ acts freely.
It is therefore $H$.
\end{proof}

The action of $\G$ on $\mathcal B$ is faithful. Indeed the
original graph has no four-cycle, as follows also from~\eqref{eq:inc} by comparing two common neighbours in the
first two coordinates. An automorphism fixing the initial
$\mathcal B$-vertex therefore acts by an automorphism of the
regular group $H$. It permutes the $q$ subgroups corresponding
to the neighbours of that vertex. Consequently
\begin{equation}\label{eq:local}
                 T_x(a)\longmapsto T_{\sigma(x)}(g_x(a)),
\end{equation}
where $\sigma$ permutes $F$ and the $g_x$ are additive
permutations of $F$. If every such map has $g_x$ independent
of $x$, the $\mathcal B$-label increments on every path transform
by one additive permutation. Summing along a path from the
initial vertex then recovers the second invariant partition,
a contradiction. We are left with a concrete question about~\eqref{eq:local}. When can two of the maps $g_x$ differ?

\section{Odd characteristic and the two ternary exceptions}\label{sec:odd}

In odd characteristic the first coefficient of the matrices~\eqref{eq:slope} usually suffices. We first isolate a fact
about low-degree curves which will apply again in characteristic
two.

\begin{lemma}\label{lem:curve}
Let $v(s)=(1,s,\ldots,s^n)^{\mathsf T}$, $n\ge1$, and let
$\pi$ permute $F$. Suppose an $(n+1)$-square matrix $M$ over
$F$ satisfies
\[
                       Mv(s)=c(s)v(\pi(s))\qquad(s\in F).
\]
If $q>2n$, the function $c$ is constant. The same conclusion
holds for $(n,q)=(4,8)$.
\end{lemma}
\begin{proof}
If $M=0$, the first coordinate of $v(\pi(s))$ gives
$c(s)=0$ for every $s$. Suppose now $M\ne0$. If its rank were $j<n+1$, at most $n+1-j$
of the columns $v(s)$ could lie in its kernel, and its image
could contain at most $j$ of the distinct columns $v(\pi(s))$,
by the Vandermonde determinant. This would give $q\le n+1$.
Thus $M$ is invertible and $c$ never vanishes.

If $q>2n$, write $F_0,\ldots,F_n$ for the row polynomials of
$Mv(s)$. Each has degree at most $n$. The equalities
$F_0 F_{j+1}=F_1 F_j$ hold identically by the root bound.
Write $F_1/F_0=P/Q$ in lowest terms. Then
$F_j=F_0(P/Q)^j$ and $Q^n$ divides $F_0$. A nonconstant
$Q$ would be linear and give a field zero of $F_0$. Thus
$Q$ is constant. The ratio is nonconstant since $\pi$ is a
permutation, so $\deg F_n\le n$ forces $F_0$ to be constant.

If $(n,q)=(4,8)$, use the orthogonal complement of the row
space instead. Let $V$ have columns $v(s)$ and $Z$ have columns
$z(s)=(1,s,s^2)^{\mathsf T}$. Then $\ker V=\operatorname{im} Z^{\mathsf T}$,
since the sums of powers of degrees $0$ through $6$ over $F$
vanish and the ranks are $5$ and $3$. Write $MV=VR$, with
$R e_s=c(s)e_{\pi(s)}$, where $(e_s)_{s\in F}$ is the
standard basis of $F^F$. The matrix $R$ preserves $\ker V$,
so $R Z^{\mathsf T}=Z^{\mathsf T}L^{\mathsf T}$ for some
invertible $L$. Reading row $\pi(s)$ gives
$Lz(\pi(s))=c(s)z(s)$. The degree-two case proves the claim.
\end{proof}

Here is how to use the lemma. Suppose the abelianization of $H$
is an additive space over $F$ in which the elements $T_x(a)$
have coordinates $a v(x)$. Write the map induced by~\eqref{eq:local} as $\sum_i M_i z^{p^i}$ on column vectors,
with powers taken coordinatewise, and write
$g_x(a)=\sum_i c_i(x)a^{p^i}$. Comparing coefficients of $a^{p^i}$, for $0\le i<e$,
gives
\begin{equation}\label{eq:moore}
              M_i v(x^{p^i})=c_i(x)v(\sigma(x)).
\end{equation}
Since $x\mapsto x^{p^i}$ permutes $F$, the lemma shows that
every $c_i$ is constant in its stated range. This is exactly
the independence of $g_x$ that we need.

\subsection{The first coefficient}

Let $q$ be odd. In~\eqref{eq:slope} the matrices $N_x$ at any
three distinct arguments form a basis of $\slie(F)$, by the
Vandermonde determinant. Thus these three subgroups generate
the entire principal congruence group
\[
 \widehat H=\ker\big(\SL(F[t]/(t^{r+1}))\longrightarrow\SL(F)\big).
\]
Indeed their first coefficients span the space of traceless
matrices. Bracketing a term of degree one with terms in degree
$j$ generates all traceless terms in degree $j+1$, because
$[\slie(F),\slie(F)]=\slie(F)$. Cancelling successive terms
proves the assertion, including Lemma~\ref{lem:delete} for odd
$q\ge5$. The same proof identifies the lower central series
$\gamma_1=\widehat H$, $\gamma_{i+1}=[\gamma_i,\widehat H]$
with congruence modulo $t^i$ at level $i$. For $H$ take the
images of these subgroups under the projection in
Section~\ref{sec:one}.

The abelianization of $H$ is consequently given by the visible
first coefficients. Absorbing signs into the choice of basis,
the directions are
\[
   v(x)=(1,x,x^2)^{\mathsf T},\qquad
   v(x)=(1,x)^{\mathsf T}
       \quad\text{if $\mathcal A$ consists of lines and $r=2$}.
\]
For $q\ge5$, Lemma~\ref{lem:curve} applied to~\eqref{eq:moore}
finishes the proof.

\subsection{Three independent directions}\label{sec:three}

Let $q=3$. Every permutation of the three labels is affine.
Translations of $\mathcal A$-labels fixing the initial
$\mathcal B$-vertex and scalings of these labels realize all
of them, without changing the increments $a$. After composition
we can therefore write~\eqref{eq:local} as
\[
                T_x(1)\longmapsto T_x(\varepsilon_x),
                           \qquad \varepsilon_x\in\{1,-1\}.
\]
Do these three signs have to agree? They do as soon as we see the
upper right coefficient in degree three. Indeed
\[
           [[N_x,N_y],N_x]=-2(x-y)^2N_x
\]
with matrix brackets. For $y\ne x$ this is independent of $y$
and has nonzero upper-right entry. Thus the two group commutators
$[[T_x(1),T_y(1)],T_x(1)]$ with $y\ne x$ agree modulo
$\gamma_4(H)$. Applying the automorphism multiplies their
degree-three terms by $\varepsilon_x^2\varepsilon_y$. Hence
the other two signs agree, for each $x$.

By the truncation table in Section~\ref{sec:one}, the upper
right entry in degree three survives already at $r=3$ when
$\mathcal A$ consists of lines. At $r=2$ the three first-coefficient columns $(1,x)^{\mathsf T}$
sum to zero. Their images do too, so the three signs have sum
zero in $\FF_3$ and are all equal. Thus under the one-partition
assumption $\mathcal A$ must consist of points. In that case
degree three is visible for $r\ge4$, leaving $r=2,3$.

We finish by showing directly that all signed permutations
occur in these two cases. Take $\mathcal A$ to be points, so
$H$ is the principal congruence group modulo $t^r$ acting on
lines. For $r=2$ it is elementary abelian on the three generators
$T_x(1)$. For $r=3$ it has class two and exponent three. Indeed
$(I+tM)^3=I$ modulo $t^3$ for every polynomial matrix $M$ in
characteristic three. The three pairwise commutators give a basis
in degree two, since the bracket
$\bigwedge^2\slie(\FF_3)\to\slie(\FF_3)$ is surjective between
spaces of dimension three. The class-two and exponent-three
relations allow every word to be collected as an ordered product
of three generator powers and three commutator powers. There are
$3^6$ such products and $|H|=3^6$, so there are no further
relations. Every signed permutation of the generators extends
to an automorphism.

These automorphisms preserve the sets $hT_x(F)$ as a family and
therefore act on the incidence graph. A nonconstant choice of
signs fails to preserve equality of line labels, since the
three vertices $T_x(1)$ all have label one. Thus the one-partition
case really occurs. Proposition~\ref{prop:normal} and~\eqref{eq:local} now give exactly $H\rtimes(C_2^3\rtimes S_3)$.
The orders are $3^3\cdot48$ and $3^6\cdot48$.
\section{The remaining even fields}\label{sec:even}

We now assume $q=2^e\ge4$ and $r\ge3$. The matrices $N_x$
still span the traceless matrices, but their brackets span only
the scalar matrices. In the abelianization we must therefore
keep some information from the second coefficient as well.
In fields of order at least eight this turns the conic of
Section~\ref{sec:odd} into a curve of degree four.

\subsection{Two layers of commutators}

For $h\in\widehat H$ write
\[
             h= I+t\begin{pmatrix}A&B\\C&A\end{pmatrix}
                         + t^2 M_2+\cdots
\]
and let $\operatorname{off}(M)$ denote the pair of off-diagonal
entries, upper first. If $a_x$ is the sum of the parameters of
the factors of direction $x$ in a product for $h$, then
\begin{equation}\label{eq:second}
 \begin{aligned}
        (B,A,C)&=\sum_x a_x(1,x,x^2),\\
        \operatorname{off}(M_2)&=(AB,AC)+\sum_x a_x^2(x,x^3).
 \end{aligned}
\end{equation}
Indeed $\operatorname{off}(N_xN_y)=(x+y,xy(x+y))$, and the
terms with equal directions cancel in the displayed expression.
The first three quantities and the two square roots of the
corrected second coefficients are additive.

\begin{lemma}\label{lem:derived}
Let $D=[\widehat H,\widehat H]$. It consists of all principal
congruence matrices trivial modulo $t^2$ with scalar coefficient
in degree two. The subgroup $[D,\widehat H]$ consists of those
trivial modulo $t^4$ with scalar coefficient in degree four.
In each description ignore degrees beyond $r$.
\end{lemma}
\begin{proof}
Through degree three, direct multiplication gives
\begin{equation}\label{eq:early}
 [T_x(a),T_y(b)]
   =I+d t^2I+d t^3(aN_x+bN_y)\pmod {t^4},
                       \qquad d=ab(x+y)^2 .
\end{equation}
In particular every scalar occurs in degree two. For a fixed
$d\ne0$ set $a=b=\sqrt d/(x+y)$. The degree-three off-diagonal
pair is $(0,d\sqrt d\,(x+y))$. Comparing two such commutators
with the same $d$ gives the entire second direction with degree
two zero. For distinct fixed nonzero $a,b$, varying $x+y\ne0$
makes the first coordinate $d(a+b)$ run through $F^\times$.
Cancel degree two using an equal-parameter commutator and
remove the unwanted second coordinate as above.

To get the scalar in degree three and to continue, take
$h=I+t^j M+\cdots$ with $j\ge2$ and
$\operatorname{off}(M)=(\beta,\gamma)$. For $w=[h,T_x(a)]$ one has
\begin{equation}\label{eq:late}
 \begin{aligned}
  w&=I+t^{j+1}\eta I\pmod {t^{j+2}},\qquad \eta=a(\gamma+x^2\beta),\\
  \operatorname{off}([t^{j+2}]w)&=a\eta(1,x^2).
 \end{aligned}
\end{equation}
Indeed through degree $j+1$ the difference
$hN_xh^{-1}-N_x$ is the matrix bracket $[h-I,N_x]$, since
$2j>j+1$. The two relevant coefficients of $h-I$ are traceless
by the determinant condition. Both brackets are scalar, and
multiplication by the final $I+atN_x$ gives the second formula.

For $j=2$ we can choose $(\beta,\gamma)=(0,\gamma)$ with $\gamma$ arbitrary
while making the first layer zero. By~\eqref{eq:second}, after
putting $s=\sqrt x$ the five linear forms have weights
$1,s^2,s^4,s,s^3$. For $q\ge8$ they are independent by the
polynomial root bound. For $q=4$ we have $s^4=s$ and the other
four distinct powers are independent. In either case the last
form is free. Thus $\eta$ in~\eqref{eq:late} is arbitrary for
every $x$ and $a\ne0$.

This supplies the scalar in degree three, completing that layer
of $D$. Keeping $\eta\ne0$ fixed and comparing two values of $a$
also gives every multiple of $(1,x^2)$ at degree four, with
all lower terms zero. Two choices of $x$ suffice. Repeating~\eqref{eq:late} with $j=3,4,\ldots$ supplies at each step the
scalar at $j+1$ and the off-diagonal pair at $j+2$ with lower
terms zero. The pair at $j+1$ is already available. Cancelling
successive terms proves the assertion for $D$. Starting this
last induction with $j=3$ and $h\in D$ gives the asserted
subgroup of $[D,\widehat H]$. Conversely the leading scalar
of an element of $D$ commutes with every matrix. Its degree-three
coefficient is traceless, so the first possible commutator
coefficient is scalar in degree four. This gives equality.
\end{proof}

\subsection{At least eight elements}

For $q\ge8$, Lemma~\ref{lem:derived} and~\eqref{eq:second}
identify $\widehat H/D$ with $F^5$, in which $T_x(a)$ maps
to $a v(s)$ with
\[
      s=\sqrt x,\qquad v(s)=(1,s,s^2,s^3,s^4)^{\mathsf T}.
\]
Every five distinct directions span. In particular we may
delete any one direction and still generate the abelianization.
The remaining generators then generate $\widehat H$ itself.
Indeed a proper subgroup of a finite $2$-group lies in a maximal
subgroup of index two, which contains the commutator subgroup. This completes the proof
of Lemma~\ref{lem:delete}. The same count shows that
$\widehat H$ is the full principal congruence group. The first layer and
both off-diagonal entries in the next layer can be prescribed,
and the lemma gives the rest.

In $H$ the same abelianization survives except when $\mathcal A$
consists of lines and $r=3$. In this case the lower entry of
degree two disappears. We can change it freely before projection
by a pure lower transvection of degree two in $\widehat H$.
Thus the abelianization in this case has exactly the four
coordinates
\[
                    v(s)=(1,s,s^2,s^4)^{\mathsf T}.
\]
For the five coordinates apply~\eqref{eq:moore} and
Lemma~\ref{lem:curve}, with $s\mapsto\sqrt{\sigma(s^2)}$
as the permutation. It follows that $g_x$ is independent of
$x$.

For the four coordinates, any three distinct columns are
independent. Four distinct columns are dependent precisely when
their arguments sum to zero. Indeed the determinant is the
Vandermonde product times the sum of the arguments, as follows
by factoring out the Vandermonde and comparing the leading
term. When the sum is zero the columns themselves sum to zero,
so the only dependence up to scaling has all coefficients equal.
Apply~\eqref{eq:moore} to such a quadruple, again with $s$ as
parameter. On the image columns the four coefficients must
all be equal, including the possibility that all vanish. Every
two arguments occur in such a quadruple. Each coefficient
function is therefore constant, as required.

\subsection{Four elements}\label{sec:four}

Assume $q=4$ and $r\ge3$ throughout this subsection.
The four directions are independent in the abelianization
of $\widehat H$. The projection to $H$ can lose one of these
coordinates when $\mathcal A$ consists of lines and $r=3$.
We use commutators to handle both projections at once. Every permutation
of $\FF_4$ is affine semilinear, since there are $4\cdot3\cdot2$
such maps. Translations and scalings of the $\mathcal A$-labels
and a common field automorphism realize them while fixing the
initial $\mathcal B$-vertex. Thus we may arrange $\sigma=\id$
in~\eqref{eq:local}. Each $g_x$ is now $a\mapsto c_x a$ or
$a\mapsto c_xa^2$.

\begin{lemma}\label{lem:scales}
Assume $q=4$ and $r\ge3$. For the local maps in~\eqref{eq:local}, if $\sigma=\id$ and $g_x(a)=c_x a$
with $c_x\in F^\times$ for all $x$, then the $c_x$ are equal.
\end{lemma}
\begin{proof}
The scalar coefficient in degree two survives on the image
of $D$ in $H$ in both projections. Compose the projection
$D\to [H,H]$ with the given automorphism and then take this
scalar. This additive functional on $D$ vanishes on
$[D,\widehat H]$ because the automorphism preserves
$[[H,H],H]$ and that subgroup has zero coefficient in degree
two. By Lemma~\ref{lem:derived} the quotient $D/[D,\widehat H]$
embeds in the space of the scalar in degree two, the traceless
term in degree three and the off-diagonal pair in degree four,
omitting degrees above $r$. These coordinates add since all cross terms
in degree four are scalar.

On $[T_x(a),T_y(b)]$ the functional has value
$c_x c_y ab(x+y)^2$. The coefficients through degree three
are given in~\eqref{eq:early}. The degree-four off-diagonal
pair is
\[
                         a^2b^2(x+y)^3(1,xy),
\]
by expanding $(T_x(a)T_y(b))^2$. Extend the functional
$\FF_2$-linearly to the ambient space. Each coordinate
contributes a linear and a squared term over $\FF_4$. Compare
coefficients of $ab$ using $a^4=a$ and $b^4=b$. The degree-three
terms and their squares contain only $a^2b$ and $ab^2$.
We obtain constants $\alpha,\beta,\gamma$ such that
\begin{equation}\label{eq:four}
 c_xc_y(x+y)^2
    =\alpha(x+y)^2+(\beta+\gamma x^2y^2)(x+y)^6 .
\end{equation}

Set $s=x^2$, $\upsilon=y^2$, $d_s=c_x$. For $s\ne \upsilon$ the last
sixth power is $1$. Taking $\upsilon=0$ gives
$d_s d_0=\alpha+\beta/s$ for $s\ne0$. Since these values
are nonzero, either $\alpha$ or $\beta$ vanishes. If $\beta=0$,
the three $d_s$ for $s\ne0$ equal a common $c$. For distinct
nonzero $s,\upsilon$ put $u=s+\upsilon$. Then $s\upsilon=1/u$ and~\eqref{eq:four} gives $c^2u=\alpha u+\gamma/u$ for all
$u\ne0$. Hence $\gamma=0$ and $c^2=\alpha=c d_0$.
If $\alpha=0$, write $d_s=c/s$ on $F^\times$. The equation
becomes $c^2/u=\beta+\gamma/u$ for every $u\ne0$, forcing
$\beta=0$, a contradiction.
\end{proof}

For general $g_x$, conjugate a common multiplication by a
generator $\lambda$ of $F^\times$ by our automorphism. The
result fixes each direction and multiplies its parameter by
$\lambda$ or $\lambda^2$ according to the local Frobenius
choice. Lemma~\ref{lem:scales} forces a common choice, so
$g_x(a)=c_x a^\theta$ for one $\theta$. To compare $c_x$
without changing the direction permutation, conjugate instead
a translation of directions $x\mapsto x+b$, which acts trivially
on the parameter. Explicitly, if $h$ is our map and $S_b$ is this translation,
$S_b^{-1}hS_bh^{-1}$ fixes each direction $x$ and scales
its parameter by $c_{x+b}/c_x$. By the lemma this ratio is constant in $x$.
Replacing $x$ by $x+b$ inverts the ratio, so it is one in
$F^\times$. Every $c_x$ is therefore the same.

We have shown that in characteristic two the second partition
is always recovered. This concludes the proof of
Theorem~\ref{thm:group}.
\appendix
\section{An elementary proof by walks}\label{sec:fans}

This appendix gives a second proof of Theorem~\ref{thm:which}
for every even field. It needs the edge model in
Section~\ref{sec:edges} and two explicit commutator identities
from there. It does not use the results on permutation groups.
Lazebnik and Viglione~\cite[proof of Theorem~1]{LV} distinguish
the sides in dimension three by counting paths of length four
with common endpoints. We begin with their case and their
even-field interchange. In higher dimensions we use longer
walks and, when the endpoint test alone is insufficient, the
second step of each walk.

For $k=4r-5$ consider all the nonbacktracking walks of length
$2r$ from $v$ to a fixed vertex $z$. They form a \emph{fan}
from $v$ if they use every neighbour of $v$ as first vertex
after $v$ and every neighbour of $z$ as penultimate vertex.
We call these walks the rays.
This definition is preserved by every graph isomorphism. We
need no assumption on the girth.

\subsection{A warm-up in dimension three}

Take $r=2$. From the zero point the words
$U(s)V(1)U(1)V(-1)$, $s\in F$, end at the common point
$(0,-1,-1)$. Their first and last line labels are $s$ and
$s+1$, giving a fan. What would a fan from the zero line look
like? For a ray $V(s)U(b)V(c)U(d)$ write $m=s+c$ and let the
terminal line be $[B,Y,Z]$, with square brackets denoting
line coordinates in this subsection. Here $b,c,d$ are nonzero.
By~\eqref{eq:inc},
\[
       B=b+d,\qquad Y=sB+cd,\qquad Z=mY-sbc.
\]
Hence $m\ne s$, $mB-Y=bc\ne0$ and $s(mB-Y)=mY-Z$.
Since every $m$ occurs, $B=0$ and $Y\ne0$. In odd characteristic
the ray starting at $s=Z/(2Y)$ would have $m=s$, a contradiction.
In characteristic two there is an explicit interchange
\[
 (x,u,v)\longmapsto[x^2,v+xu,u^2],\qquad
 [y,h,w]\longmapsto(y,w,yw+h^2).
\]
It preserves incidence by substitution and its square is
coordinatewise squaring. Together with the odd-characteristic
obstruction, this proves the dimension-three interchange
criterion of~\cite{LV}.

\subsection{Constructing fans from points}

Let $q\ge4$ be even. Use $t=X^2$ and switch to the unscaled
form of a matrix by dividing its upper-right entry by $X$ and
multiplying the lower left by $X$. Write these unscaled shears as
\[
        \widetilde U(a)=\begin{pmatrix}1&a\\0&1\end{pmatrix},\qquad
        \widetilde V(b)=\begin{pmatrix}1&0\\bt&1\end{pmatrix}.
\]
Starting at the zero point we use the word
\begin{equation}\label{eq:ray}
      W=\widetilde U(s)\widetilde V(b_1)\widetilde U(c_1)\cdots \widetilde U(c_{r-1})\widetilde V(b_r)
        =\begin{pmatrix}A&B\\tK&D\end{pmatrix}
\end{equation}
with all parameters except possibly $s$ nonzero. At the zero
line we first interchange the axes in the scaled model and
then use the same notation. The first and last neighbour labels
are $s$ and $m=B(0)$. To compare endpoints we multiply on the
right by $\widetilde U(m)$, which resets the opposite label to zero.
Lemma~\ref{lem:edges} now says to compare $A,B,K,D$ modulo
$t^r$ in the normalized matrices, with just one exception.
For a point start we ignore $[t^{r-1}]B$, and for a line start
we ignore $[t^{r-1}]K$.

\begin{lemma}\label{lem:fold}
Let $F$ be a finite field of even order $q\ge4$. For every
$r\ge2$ there are two alternating products $M_0,M_1$, indexed
by $i\in\{0,1\}$,
of length $2r-1$ starting and ending with $\widetilde V$, with all
parameters nonzero, of the form
\[
    M_i=\begin{pmatrix}A_i&B_i\\t^r&D_i\end{pmatrix},
      \qquad D_1=D_0+t^{r-1},\qquad A_i=D_i+\epsilon t^{r-1},
\]
where $\epsilon\in\{0,1\}\subseteq F$ is zero for even $r$
and one for odd $r$. In both products $D_i(0)=1$. For even $r\ge4$ we
may require $B_i(0)=1$.
\end{lemma}
\begin{proof}
Choose $z\notin\{0,1\}$. For $r=2$ take
$\widetilde V(1/w)\widetilde U(w^2)\widetilde V(1/w)$ with $w=z+i$, viewing $i$ in $F$. Its diagonals are $1+wt$.
Thus $D_i(0)=1$ in the base case. The following two operations
preserve this equality and suffice to construct all pairs.

To pass from $r$ to $2r$ take $M'_i=M_i^{-1}\widetilde U(1)M_i$.
The lower entry is $t^{2r}$, both diagonals are $1+t^rD_i$
and the upper entry is $D_i^2$. The new length is $4r-1$.

To pass from $r$ to $2r-1$ choose $j$ with
$D_j=A_i+t^{r-1}$. Thus $A_j=D_i+t^{r-1}$. Form $M'_i=M_jM_i$.
Its lower entry is $t^r(A_i+D_j)=t^{2r-1}$, and the determinant
identities of the two factors give
\[
             D'_i=1+t^{r-1}D_i,\qquad A'_i=1+t^{r-1}A_j.
\]
These are the required diagonal relations. The two middle $\widetilde V$
factors merge, giving length $4r-3$. Their merged parameter
cannot vanish. In an alternating word of length $2h-1$ starting
and ending with $\widetilde V$, the coefficient of $t^h$ in the lower
entry is the product of all letters, here one. The two operations
reach every integer $r\ge2$.
\end{proof}

Use one $M_i$ as the tail after $\widetilde U(s)$ in~\eqref{eq:ray}.
Writing $d=B_i(0)$ gives $m=s+d$. Varying $s$ and normalizing
the last label amounts to replacing $M_i$ by $\widetilde U(s)M_i\widetilde U(s)$
and then multiplying by $\widetilde U(d)$. The diagonals change by $st^r$
and the upper entry by $s(A_i+D_i)+s^2t^r$. These changes
are invisible at a point start. Thus there is always a fan
from the zero point. For even $r\ge4$ the first parameter $b_1$ may be prescribed
as any nonzero field element. Alternatively the shift
$d=B_i(0)$ may be prescribed as any nonzero field element. Indeed diagonal
conjugation scales all $\widetilde V$ parameters by one scalar and all
$\widetilde U$ parameters by its reciprocal, and initially $d=1$.

\subsection{What a fan from a line remembers}

\begin{lemma}\label{lem:linefan}
Let $r\ge3$. A fan from the zero line can exist only if $r$
is even. In any such fan the first change $b_1$ after $s$
and the sum $s+m$ are each constant across all rays.
\end{lemma}
\begin{proof}
We keep the full polynomials of~\eqref{eq:ray} until the end
of the calculation. The degrees of $B,K,D$ are at most $r-1$.
For $K,D$ they are exactly $r-1$. Write $u=[t^{r-1}]K\ne0$.
Taking the highest terms in the alternating product gives
\[
          [t^r]A=su,\qquad [t^{r-1}]B=s[t^{r-1}]D .
\]
Here $u$ is the product of all parameters after $s$.

The visible entries after normalization at the common endpoint
give fixed polynomials $A_0,B_0,D_0$ of degree at most $r-1$
and $K_0$ of degree at most $r-2$. We first truncate the
normalized matrix and then solve back for the original entries,
using their degree bounds. For each ray this gives the exact
equalities
\begin{equation}\label{eq:common}
 \begin{aligned}
   A&=A_0+su t^r,& B&=B_0+mA_0,\\
   K&=K_0+u t^{r-1},& D&=D_0+mtK_0 .
 \end{aligned}
\end{equation}
In particular $A_0(0)=D_0(0)=1$. The leading coefficient of
$D$ is affine in $m$ and never vanishes, so
$[t^{r-2}]K_0=0$ and $d=[t^{r-1}]D_0\ne0$. With
$a=[t^{r-1}]A_0$ and $b=[t^{r-1}]B_0$ we obtain
\begin{equation}\label{eq:aff}
                         sd=b+ma .
\end{equation}
Thus $a\ne0$ because every $s$ occurs. Removing the final
$\widetilde V(b_r)$ makes the lower entry $t(K+b_rD)$, where the
parenthesis has degree exactly $r-2$ by the same product rule.
Since $[t^{r-2}]K=0$, the coefficient $[t^{r-2}]D$ cannot
vanish for any $m$. Its affine dependence on $m$ now gives
$[t^{r-3}]K_0=0$ as well. Thus $\deg K_0\le r-4$.

Insert~\eqref{eq:common} into $AD+tBK=1$. The result is
\begin{equation}\label{eq:rigidity}
 \frac{A_0D_0+tB_0 K_0-1}{t^r}
        = u\big(B_0+mA_0+sD_0+sm tK_0\big).
\end{equation}
For $r=3$ the bound on $K_0$ means $K_0=0$, with
$\deg0=-\infty$. The left side has degree $r-2$ and leading coefficient $ad$.
At degree $r-2$ the parenthesis on the right is affine in
$m$, by~\eqref{eq:aff} and the degree bound on $K_0$.
It never vanishes, so it is constant. Hence $u$ is constant.
Substitute $s=(b+ma)/d$ into~\eqref{eq:rigidity}. The
coefficient of $m^2$ must vanish since the identity holds at
more than two values of $m$. It is $u(a/d)t K_0$, so $K_0=0$.
The linear coefficient then gives $A_0=(a/d)D_0$. Taking
constant terms yields $A_0=D_0$ and $a=d$.
The common visible endpoint therefore has zero lower entry
and equal diagonal entries.

Equation~\eqref{eq:aff} now makes $s+m$ constant. The top
coefficient $a$ of $A_0$ is the product of the parameters
after $b_1$. Indeed removing $\widetilde U(s)$ leaves the top row of the
tail and changes $A$ only by $su t^r$, since $K_0=0$.
Therefore $b_1=u/a$ is constant as well.

Finally $D=D_0$ and $D^2\equiv1\pmod {t^r}$ by the determinant.
If $r=2h+1$, then $D\equiv1\pmod {t^{h+1}}$. Restore the
scaled variable $X$. The bottom row of the tail is now
$(0,1)$ modulo $X^{2h+2}$, since its lower entry is
$uX^{2r-1}$. Split the tail as $PQ$ of lengths $2h+1$ and
$2h$. The bottom rows of $P$ and $Q^{-1}$ must agree modulo
$X^{2h+2}$. But the former has degree exactly $2h+1$, because
its first factor is a lower shear and all parameters are nonzero, whereas
the latter has degree at most $2h$. This is impossible.
\end{proof}

\subsection{How the second steps recover the labels}

If $r$ is odd, Lemmas~\ref{lem:fold} and~\ref{lem:linefan}
already distinguish points from lines. Suppose $r$ is even,
$r\ge4$, and an interchange fixes the initial edge as a set.
At each vertex $w$ it induces a permutation $f_w$ of the labels
of the neighbours. For a point $v$ with label $x$, all $f_w$
for $w$ adjacent to $v$ agree at $x$. They also agree at every
$y\ne x$. To see this, translate to the initial edge and use
a point fan with $b_1=y-x$, then translate back. Along all
its rays the second vertices after $v$ have label $y$. The
image is a line fan, so all those vertices again have a common
label by Lemma~\ref{lem:linefan}. Translations add a constant
on each side and hence preserve the equalities used here.

Applying the argument to the inverse interchange gives the
same assertion with the sides reversed, since equality of
the inverse permutations at the image vertices implies equality
of the original permutations. Connectedness of the fixed
component now gives a single permutation for each type
of label. Both fix zero. If $f$ acts on line labels, use
point fans with prescribed $m=s+d$ for each $d\ne0$.
Lemma~\ref{lem:linefan} says that $f(s+d)+f(s)$ is independent
of $s$. Setting $s=0$ proves additivity. The inverse
interchange gives additivity for the other permutation too.

For completeness we give the final contradiction using only
injectivity and the resulting rule for changes. We now return
to the scaled shears $U,V$ of Section~\ref{sec:edges}. Fix distinct $b,c\ne0$ in~\eqref{eq:g5}
and vary $a\ne0$. Starting from $g_5$ commute with the
opposite shear repeatedly as in~\eqref{eq:pair}, using
parameter one until the last step, which uses $x$. Since
$N=2r$ is a multiple of four, the last distinguished entry
is upper right. With $d=a^2bc(b+c)$ the resulting word is
\[
        I+xdX^{N-2}I+x^2dX^{N-1}E_{12}\pmod{X^N}.
\]
For $N=8$ the first commutation is already the last one.
Take two different nonzero $a$ and set $x=1/a^2$ for each.
These words agree on the edge because $xd$ is fixed and
the top upper entry is invisible.

After interchange the same calculation holds with directions
reversed and parameters sent through the two permutations.
All intermediate distinguished coefficients remain nonzero.
Writing the final parameter as $x'$ and the previous coefficient
as $d'$, both $x'd'$ and $(x')^2d'$ are now visible. Their
ratio determines $x'$. The two different $x$ must therefore
have the same image, a contradiction.

This proves the negative direction for all even fields of
order at least four. No zero-edge flip exists in these dimensions. The interchanges of Section~\ref{sec:edges},
the dimension-three formula and the binary cycles cover the
positive direction. Over an even field, a zero-edge flip exists
exactly when $q=2$, $k=3$ or $k\not\equiv3\pmod4$.
\section{Scope of the formal proof and finite checks}\label{sec:scope}

The Lean~4.34.1 supplement starts with two copies of the functions
from $\operatorname{Fin} k=\{0,\ldots,k-1\}$ to $F$, with
index $i-1$ representing coordinate $i$ in the incidence equations~\eqref{eq:inc}. It proves the following statements of
Theorem~\ref{thm:which}. Declaration names are in the namespace
\texttt{Fan}.
\begin{itemize}
\item \texttt{even\_transitive\_iff} and \texttt{even\_component\_iff}
give the exact criterion over every finite field of even order for
the whole graph and for each component, respectively.
\item \texttt{graph\_semisymmetric} and
\texttt{component\_semisymmetric} give regularity, transitivity
on unordered edges and failure of vertex transitivity when
$q\ge4$ is even and $k=4r-5$ with $r\ge3$.
\item \texttt{flip\_three\_iff} covers $k=3$ in either
characteristic, and \texttt{symmetric\_precision} gives an
interchange for $k\not\equiv3\pmod4$. Here a flip interchanges
the two endpoints of the zero edge. The equivalences
\texttt{vertex\_iff\_flip} and \texttt{component\_iff\_flip}
relate this normalization to vertex transitivity.
\end{itemize}
The proof over even fields follows Appendix~\ref{sec:fans}.
It assumes neither the classification of finite simple groups
nor the girth bound. The group structures and orders in
Theorem~\ref{thm:group} and the negative direction of
Theorem~\ref{thm:which} for odd fields in dimensions $7,11,\ldots$
are proved on paper.

As a separate check, we constructed components directly from~\eqref{eq:inc} and computed automorphism orders with and without
a two-colouring distinguishing the parts. We used
\textsc{bliss}~\cite{JK} in $39$ cases and repeated the $34$
cases with at most $8\,192$ vertices using
\textsc{nauty}~\cite{MP}. Both computations agree with the
formulas in every case tested. These finite cross-checks are not
inputs to any proof. The table shows
the five exceptions in Theorem~\ref{thm:group} and the first
even-field example distinguished by the walks in
Appendix~\ref{sec:fans}. Compare the computations already in~\cite[Table~7.1]{E} and~\cite[Table~2]{G}.
\[
\begin{array}{crrr}
 (k,q)& \lvert V(CD(k,q))\rvert & \lvert\G\rvert &\lvert\Aut CD(k,q)\rvert \\ \hline
 (3,4)&128&9\,216&18\,432\\
 (4,4)&128&9\,216&18\,432\\
 (4,8)&8\,192&924\,844\,032&1\,849\,688\,064\\
 (3,3)&54&1\,296&1\,296\\
 (7,3)&1\,458&34\,992&34\,992\\ \hline
 (7,4)&2\,048&73\,728&73\,728
\end{array}
\]
The supplement includes the case list, the computations, the
formal statements and instructions for checking the proofs. Its
provisional source repository is
\url{https://github.com/king-tero/lazebnik-ustimenko-automorphisms}.

\paragraph{Disclosure.}
The author used AI in the research, Lean formalization, verification and writing of this work.

\clearpage
\begingroup
\small\raggedright

\endgroup
\end{document}